\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,graphicx,xcolor,microtype,booktabs,longtable,array,calc}
\usepackage[margin=1.02in]{geometry}
\definecolor{ink}{HTML}{174862}
\usepackage[colorlinks=true,urlcolor=ink,linkcolor=ink]{hyperref}
\usepackage{xurl}

\title{The rank problem for extreme complex quantum observables and flagged instruments}
\author{John Tripodo}\date{December 2026}
\begin{document}\maketitle
\begin{abstract}
We give an elementary proof of the numerical rank criterion for extreme finite-outcome complex positive operator-valued measures, as posed in the literature on finite observables. A positive integer rank vector \((r_i)\) in dimension \(d\) is realizable exactly when its total rank is at least \(d\), the ranks of every two distinct outcomes sum to at most \(d\), and its square sum is at most \(d^2\). We prove the more general criterion for fixed-classical-output quantum instruments with differing quantum output dimensions. In place of a geometric incidence argument, we count rank strata of linear relations over finite fields, then polarize and specialize to physical Kraus products. This yields an exact Gaussian-integer raw witness with coordinates bounded by \(2r_i+1\) in each tag. A rational Cayley chart gives exactly normalized witnesses over \(\mathbb Q(i)\) with explicit bit bounds and a randomized expected-polynomial-time construction in the expanded matrix dimensions. We compare the criterion with general quiver-Hom and Ext formulas, which already provide an abstract recursive solution to generic rank calculations. The finite-dimensional real-symmetric analogue follows from earlier work on quadrics containing generic disjoint linear spaces.

\end{abstract}
\section*{1. Definitions and the theorem}

Let \(d\ge1\), let \(g\ge1\) be the number of nonzero classical outcomes, and let \(b_i,r_i\ge1\) be output dimensions and requested Choi ranks. A flagged instrument from \(M_d(\mathbb C)\) to \(\bigoplus_{i=1}^g M_{b_i}(\mathbb C)\) consists of CP maps \[
\Phi_i(A)=\sum_{a=1}^{r_i}K_{ia} A K_{ia}^*, \qquad K_{ia}\in M_{b_i,d}(\mathbb C),
\qquad \sum_{i,a}K_{ia}^*K_{ia}=I_d.
\] The rank of the Choi matrix of \(\Phi_i\) equals the dimension of the complex span of its Kraus matrices. Extremality is in the convex set of instruments with these fixed domain and flagged output algebra, not the nonconvex set with ranks prescribed. Zero Choi-rank outcomes are zero operations and can be added or removed; extremality is unaffected, since a PSD block averaging to zero must vanish in both summands.

\textbf{Theorem 1.} Put \(S=\sum_i r_i^2\) and \(N=\sum_i b_i r_i\). An extreme instrument with these Choi ranks exists if and only if \[
N\ge d,\qquad S\le d^2,\qquad
r_i\le b_i(d-r_j)\quad(i\ne j,\ b_j=1).
\tag{1}
\] Whenever (1) holds, almost every complex raw Kraus array, normalized by a common invertible right congruence, realizes the ranks and extremality. The individual bounds \(r_i\le d\) follow from \(S\le d^2\).

\textbf{Corollary 2 (POVM rank problem).} Set \(b_i=1\) for all \(i\). A positive rank list is realized by an extreme complex POVM on \(\mathbb C^d\) if and only if \[
\sum_i r_i\ge d,\qquad \sum_i r_i^2\le d^2,\qquad
r_i+r_j\le d\quad(i\ne j).
\tag{2}
\] This includes one nonzero outcome, necessarily rank \(d\). For the binary case the first and third conditions give complementary ranks summing to \(d\). These are existence statements and not claims that every choice of supports works.

The rank problem was formulated explicitly in Schmidt {[}2{]}, §7.1 (39)--(41), which leaves the general case open. Its pair constraint is understood for distinct components, as required by the trivial one-outcome example and the preceding disjoint-support criterion. Haapasalo and Pellonpää {[}1{]} provide numerous constructions and a sufficient symmetric-packing condition, not unrestricted numerical sufficiency. The final journal manuscript {[}1{]}, §4 (pp. 8--9), credits Miguel Navascués and Heinz-Jürgen Schmidt for computer-algebra examples in low dimensions; it explicitly leaves general numerical sufficiency unsettled. Schmidt {[}2{]}, §7.5 treats dimension five. The final {[}1{]} credits Schmidt with the dimension-six profile of two threes and four twos, and dimension seven with two threes and seven twos. Dimension seven with six twos instead of seven already follows: retain the two rank-three and six rank-two blocks, omitting any supplementary rank-one blocks. The 42 retained within-block products are independent. Their supports must span the seven-dimensional space, since a support of dimension at most six permits only 36 independent complex matrices. Whitening the retained family gives exactly those eight ranks. A later explicit Lean witness for this particular profile is recorded by TrureTuring {[}8{]}; it is independent certification, not first existence. There is no priority claim for these finite cases. The literature also contains general generic-Hom algorithms applicable to the underlying algebraic problem (Section 6); hence this is a direct numerical criterion and proof, not the first general algorithm or the first characterization of extremality.

\section*{2. The extremality criterion and necessity}

For completeness, in a minimal Kraus representation an instrument is extreme if and only if the \(S\) products \(K_{ia}^*K_{ic}\), with \(a,c\) from the same tag, are complex linearly independent. This is the standard extremality criterion (see {[}3,4{]}). To see it directly, write each Choi matrix as a full-column-rank factor times its adjoint. Any Hermitian two-sided perturbation of a PSD Choi block must be supported on its range: if \(B\) is the average of two PSD matrices, a vector in \(\ker B\) lies in both kernels. Every such supported perturbation is a unique Hermitian matrix in the chosen minimal Kraus basis, by an injective congruence. Conversely sufficiently small positive and negative multiples of any supported Hermitian perturbation preserve positivity. The trace-preserving restriction is a linear equation in those coefficients, with image the corresponding within-tag products (up to transpose and exchange of coefficient indices under vectorization conventions). A complex dependence yields a nonzero Hermitian dependence by taking the Hermitian and skew-Hermitian parts of its coefficient blocks, because the product map respects adjoints. Thus absence of nonzero supported trace-zero perturbations is exactly independence. Independence of these products itself forces each Kraus list to be linearly independent, since a relation among one list gives a relation among its products (or a nonzero coefficient vector produces a vanishing \(K^*K\)).

Stack all Kraus rows to an \(N\times d\) matrix \(W\). Normalization says \(W^*W=I_d\), proving \(N\ge d\). Product independence in \(M_d\) gives \(S\le d^2\).

For any scalar tag \(j\), the \(r_j\) Kraus rows span an \(r_j\)-dimensional support \(T\subset\mathbb C^d\) after adjoints; their products span the entire matrix algebra supported on \(T\). Consider the restriction of the \(r_i\)-dimensional Kraus span at another tag \(i\) to \(T^\perp\). Its target dimension is \(b_i(d-r_j)\). If \(r_i>b_i(d-r_j)\) then there exists a nonzero Kraus linear combination \(K\) vanishing on \(T^\perp\). Its nonzero \(K^*K\) lies both in the tag \(i\) product span and in the full supported algebra of tag \(j\). This is a forbidden dependence. This proves all necessity, including the mixed scalar/quantum obstruction; no analogous scalar restriction is imposed between two genuinely quantum-output tags.

\section*{3. A dimension-free finite-field construction}

The new proof uses finite counting rather than incidence varieties. In particular the estimates below work over every finite field of sufficiently large size, without any theorem about constructible images or quiver representations.

\section*{Lemma 3 (rank counts)}

For a finite field of size \(q\ge3\), the number of \(m\times n\) matrices of rank \(s\) is \[
R_q(m,n;s)=\prod_{j=0}^{s-1}\frac{(q^m-q^j)(q^n-q^j)}{q^s-q^j}
\le 2q^{s(m+n-s)}.
\tag{3}
\] Indeed, first choose the \(s\)-dimensional image, then a surjection onto it. Counting ordered independent vectors and dividing by the number of bases proves the formula (the empty product at \(s=0\) is one). The ratio after extracting powers of \(q\) is at most \(\prod_{k=1}^{s}(1-q^{-k})^{-1}\le2\), by \(\prod(1-x_k)\ge1-\sum x_k\) and \(\sum_{k\ge1}q^{-k}=1/(q-1)\le1/2\). A uniformly sampled \(d\times r\) matrix, \(r\le d\), fails to have full column rank with probability at most \(\sum_{j=0}^{r-1}q^{j-d}\le1/(q-1)\), by revealing columns one at a time.

\section*{Lemma 4 (weighted two-endpoint inequality)}

Assume (1) except possibly \(N\ge d\). Let \(0\le l_i\le r_i\) be integers, not all zero, satisfying \[
L=\sum_i b_i l_i,\quad 2l_i\le L,\quad \sigma=\sum_i(2r_i l_i-l_i^2).
\] Then for every integer \(0\le s\le\min(d,L)\), \[
\sigma\le dL-Ls+s^2.
\tag{4}
\] Proof. Set \(p_i=l_i/L\), so \(\sum_i b_i p_i=1\) and \(p_i\le1/2\). Write \(u=\sum_i r_i p_i\), \(v=\sum_i p_i^2\). We have \(u\le d/2\). If every scalar tag has rank at most \(d/2\), all \(r_i/b_i\le d/2\), proving it. Otherwise there is a unique scalar tag \(j\) with \(r_j>d/2\), since (1) prohibits two such tags. Every other \(r_i/b_i\le d-r_j\) by (1), so \[
u\le r_jp_j+(d-r_j)(1-p_j)\le d/2.
\] For \(L\le2d\), the affine function \(f(t)=d-2u+t(v-1/4)\) is nonnegative at \(0\). Also \[
2d f(2d)=d^2-S+\sum_i(r_i-2dp_i)^2\ge0.
\] Consequently \(f(L)\ge0\), i.e. \(\sigma=2Lu-L^2v\le dL-L^2/4\). Completing the square gives (4) for all \(s\). For \(L\ge2d\), \(\sigma=S-\sum_i(r_i-l_i)^2\le d^2\), while \(dL-Ls+s^2-d^2=(d-s)(L-d-s)\ge0\). This proves (4). At equality the projectivization of the relation, not any asserted strict version of (4), provides the extra power of \(q\) needed below.

\section*{Lemma 5 (independent polarized products)}

Suppose the rank budget and scalar inequalities of (1) hold. Over \(\mathbb F_q\) choose independent uniformly random \(d\times r_i\) matrices \(X_{it},Y_{it}\) for each \(1\le t\le b_i\). Define \[
T(M_1,\ldots,M_g)=\sum_{i=1}^g\sum_{t=1}^{b_i} X_{it}M_iY_{it}^{T},\quad M_i\in M_{r_i}.
\] If \[
q>4\sum_i b_i+2^{g+2}(d+1)\prod_i(r_i+1),\qquad q\ge3,
\tag{5}
\] then some choice of frames makes \(T\) injective. More precisely the following failure probability bounds the union of noninjectivity and failure of individual frame full rank: \[
\frac{2\sum_i b_i}{q-1}
+\frac{2^{g+2}(d+1)\prod_i(r_i+1)}q < 1.
\tag{6}
\] Proof. Discard any choice in which one frame is not full column rank; its probability is bounded by the first term of (6). Fix a nonzero relation \(M=(M_i)\) and write \(l_i=\operatorname{rank}M_i\). Choose rank factorizations \(M_i=A_i B_i\) of inner size \(l_i\). The equation \(T(M)=0\) says \(UV=0\) with \[
U=[\,X_{it} A_i\,]_{i,t}\in M_{d,L}, \qquad
V=[\,B_iY_{it}^{T}\,]_{i,t}^{\mathrm{stack}}\in M_{L,d}.
\] For any fixed relation the transformations from all frame coordinates to \(U,V\) are separately surjective linear maps. Thus the induced \(U,V\) are independent and uniform. On the full-column-rank event, both \(U,V\) have rank at least every \(l_i\) (inspect one corresponding block). From \(\operatorname{im}V\subset\ker U\) we obtain \(2l_i\le L\). We need count only such rank profiles; dropping the full-rank requirement in the subsequent probability estimate can only increase the bound.

Conditional on \(\operatorname{rank}V=s\), the probability \(U\) annihilates its \(s\)-dimensional image is \(q^{-ds}\). By (3) the unconditional contribution of that rank is at most \(2q^{-dL+Ls-s^2}\). Thus the product-zero probability for each fixed relation is at most \(2(d+1)q^{-\sigma}\) by (4). The number of relations of the profile is at most \(2^g q^\sigma\) by (3). Because multiplying every \(M_i\) by the same nonzero scalar does not change the event, count projective relations, dividing by \(q-1\). This gives at most \(2^{g+1}q^{\sigma-1}\) representatives. Their combined failure probability is at most \(2^{g+2}(d+1)/q\). There are at most \(\prod_i(r_i+1)\) profiles, yielding (6). The strict bound follows from \(q\ge3\) and (5). No independence of events for different relations has been assumed. This is an explicit (coarse) finite-field existence bound, not a minimal field-size result.

\section*{Proof of Theorem 1 (sufficiency)}

Choose any prime \(q\) satisfying (5). A nonzero \(S\times S\) minor of the polarized product map over \(\mathbb F_q\) proves that the same minor as an integer-coefficient polynomial is not identically zero over \(\mathbb C\). Substitute \[
X_{it}=A_{it}-iB_{it},\qquad Y_{it}=A_{it}+iB_{it}.
\] This is an invertible complex linear substitution of independent matrix coordinates. A nonzero polynomial on complex coordinate space cannot vanish on the whole real coordinate space (induct on variables using the univariate root bound). Taking real \(A,B\) therefore gives physical Kraus matrices with independent products. A stack-spanning minor is another nonzero polynomial since \(N\ge d\); the product of the two polynomials remains nonzero, so independence and spanning can be imposed simultaneously. The zero set of a nonzero complex polynomial on real coordinate space has Lebesgue measure zero by the same induction/Fubini. Set \(G=W^*W>0\) and multiply each Kraus matrix on the right by \(G^{-1/2}\). Then their stack is an isometry, and each product is transformed by the same invertible congruence \(A\mapsto G^{-1/2}AG^{-1/2}\). Hence independence, the exact ranks and extremality persist. This completes both the POVM and flagged theorem.

\textbf{Comparison with the original geometric proof.} For the same rank profile, the relation stratum has affine dimension \(\sigma\), or projective dimension \(\sigma-1\). For fixed relation, the rank-\(s\) locus of \(V\) costs \((L-s)(d-s)\) conditions, followed by \(ds\) independent annihilation conditions on \(U\). The codimension is at least (4). Thus the projective incidence has dimension at most one less than the entire frame space, so its image cannot be dense. The finite-field proof replaces the abstract dimension argument by literal bounds (3)--(6), making all constant factors and equality cases explicit. Neither proof depends on the other.

\section*{4. Exact bounded integer witnesses}

\textbf{Theorem 6 (small raw coordinates).} For every admissible profile there is a raw Gaussian-integer Kraus array for which the real and imaginary parts of every coordinate of tag \(i\) lie in \[
\{0,1,\ldots,2r_i+1\}.
\tag{7}
\] Its stacked matrix has rank \(d\) and the within-tag product matrix has rank \(S\). Thus the entries need at most \(O(\log(d+1))\) bits before normalization. Exact normalization by positive algebraic \(G^{-1/2}\) is possible. The number of raw arrays in this guaranteed finite grid is at most \[
\prod_i (2r_i+2)^{2db_i r_i}.
\]

Proof. As above pick a nonzero product minor \(P\) after polarization, and a nonzero stack minor \(Q\). Both are polynomials in the real/imaginary coordinates with Gaussian-integer coefficients. In each term of the determinant \(P\) a variable belonging to Kraus matrix \(a\) of tag \(i\) occurs at most once per appearance of \(a\) as either product index, counting the diagonal product twice. There are \(r_i\) choices for the other index in each slot, so its individual degree is at most \(2r_i\). In the determinant \(Q\) it has individual degree at most one. Hence \(PQ\) has individual degree at most \(2r_i+1\) and total degree at most \(2S+d\). If a polynomial has degree at most \(m_j\) in variable \(j\), it cannot vanish on a Cartesian product of sets each having \(m_j+1\) distinct elements, by successive univariate interpolation. Apply this to \(PQ\). Note that this is a uniform coordinate bound, not a promise that every point in the grid works.

A deterministic exhaustive algorithm checks the two ranks by exact Gaussian-rational row elimination and stops at the first witness. A randomized alternative samples each real coordinate uniformly from \(0,\dots,2(2S+d)\); by the elementary Schwartz--Zippel bound (proved by induction using the highest-degree coefficient in the last variable), failure of \(PQ\) is less than \(1/2\). Verification is exact, so this is Las Vegas expected polynomial work in the expanded matrix dimensions, excluding an optional algebraic-square-root representation. The next theorem eliminates that normalization issue.

\textbf{Optional explicit conditioning.} For a raw witness in (7) set \(B=2\max_i r_i+1\), \(b_{\max}=\max_i b_i\), and \(C=2b_{\max}dB^2\sqrt S\). Each column of the product matrix has Frobenius norm at most \(2b_{\max}dB^2\), by the rank-one product bound and summation over output rows. Thus its operator norm is at most \(C\). A full-rank \(S\times S\) selected minor has a nonzero Gaussian-integer determinant, modulus at least one, hence minimum singular value at least \(C^{-(S-1)}\). Restricting rows can only decrease the minimum singular value of the full column matrix. Since \(\lambda_{\max}(G)\le \|W\|_F^2\le2NdB^2\), congruence by \(G^{-1/2}\) loses at most that factor in the minimum Frobenius gain. The normalized product map therefore has \[
\sigma_{\min}\ge (2NdB^2)^{-1}C^{-(S-1)}.
\tag{8}
\] This is a very conservative algebraic separation bound, not a dimension-independent or optimized experimental conditioning guarantee.

\textbf{A practical choice of chart.} Linear independence is the exact criterion, not a guarantee of good numerical conditioning. A large unscaled Hermitian parameter can put the Cayley unitary close to \(-I\). To sample exact rational normalized witnesses, try the equally spaced rational coordinates \(-1+2j/M\), \(0\leq j\leq M\), instead of the integers \(0,\dots,M\). An invertible shift and rescaling does not change the number of available values. More generally, the kernel-checked true failure bound for any set of \(L\) distinct \textbf{real} grid values is \(2NS/L\) (choose rational values if rational output is needed). Rescaling need not improve every draw, and the deterministic height constant above is stated for its original grid.

For three predeclared seeded regression examples, we compared the same coordinates before and after this affine rescaling. For each actual normalized product map \(T\), we tested several dyadic \(t\) using exact leading principal minors of \(T^*T-tI\); by Sylvester\textquotesingle s criterion these tests enclose its least squared singular value. In dimension two with four singleton effects, the bracket changed from \((2^{-26},2^{-25}]\) to \((2^{-5},2^{-4}]\). In dimension three with output dimensions and ranks both \((2,1)\) the exponents changed from 23 to 2, and with both lists \((2,2)\) from 30 to 6. Thus the least singular value itself increased by more than a factor of \(1024\) in these three comparisons. These are individual exact certificates, not a new uniform conditioning law. Reproduce the comparisons (compare\_chart\_conditioning.py); exact dyadic results (chart\_conditioning\_receipt.json).

\section*{5. Exactly normalized rational witnesses}

\textbf{Theorem 7 (Cayley certificates).} Under (1) one can choose every Kraus entry in \(\mathbb Q(i)\) and achieve exact trace normalization with no radicals. More precisely, let \(N=\sum b_i r_i\), \(S=\sum r_i^2\), and \(B'=2NS\). There exists an \(N\times N\) Hermitian Gaussian-integer matrix \(H\) whose independent real coordinates (diagonal real and real/imaginary above the diagonal) lie in \(\{0,\dots,B'\}\) such that the first \(d\) columns of \[
U(H)=(I+iH)(I-iH)^{-1}
\tag{9}
\] give a physical Kraus stack with independent products. There are at most \((2NS+1)^{N^2}\) choices in this grid. Each real or imaginary rational part of a stack entry has numerator and denominator bit length \(O(N\log(N(2NS+1)))\).

Proof. The Hermitian \(H\) makes \(I-iH\) invertible: its eigenvalues are \(1-i\lambda\) for real \(\lambda\). The two factors commute and taking adjoints gives \(U(H)^*U(H)=I\). Conversely any unitary without eigenvalue \(-1\) admits the inverse chart \(H=-i(U-I)(U+I)^{-1}\), which is Hermitian by the unitary spectral decomposition. Take any known successful normalized stack \(W\) from Theorem 1. Complete its orthonormal columns to a unitary, and multiply this unitary by a scalar unit phase avoiding the finitely many forbidden eigenvalues. The phase does not change any Kraus product. This supplies a successful point of the real Cayley chart.

Write \(\Delta=\det(I-iH)\). By Cramer\textquotesingle s rule, every coordinate of the first \(d\) columns has numerator polynomial of degree at most \(N\) over common denominator \(\Delta\), since it solves \((I-iH)W=(I+iH)_{[:,1:d]}\). A product coordinate has numerator of degree at most \(2N\) over \(\Delta\overline\Delta\) (formal conjugation changes \(i\) to \(-i\)). Some \(S\)-row minor is nonzero at the successful chart point. Its numerator polynomial is therefore nonzero and has total degree at most \(2NS\). The Cartesian-grid argument yields a successful integer Hermitian \(H\) in the stated grid. Denominators never vanish for real \(H\), and the normalized stack is automatically an isometry.

For the bit bound every entry of \(I\pm iH\) has modulus at most \(1+2B'\). Cramer\textquotesingle s determinants and \(\Delta\) have modulus at most \(D=(\sqrt N(1+2B'))^N\) by Hadamard. Rationalizing the complex denominator bounds the real numerator, imaginary numerator and positive denominator by \(D^2\), proving the assertion. For effects or Choi entries, sums of the corresponding products likewise have a common denominator \(|\Delta|^2\), with at most a further logarithmic factor from the number of summands.

Finally sample each independent coordinate uniformly from \(0,\dots,4NS\). The nonzero numerator polynomial has probability of vanishing at most \(2NS/(4NS+1)<1/2\). Compute the rational stack by exact elimination and check the product rank; reject only failed candidates. Fraction-free linear algebra (or exact rational elimination with controlled minor bounds) has polynomial bit complexity in the explicit \(N,d,S\) sizes, as does verifying the products. Independent trials therefore yield a certified witness in fewer than two trials in expectation. This is a Las Vegas construction, not deterministic polynomial-time identity testing. The polynomial degree/grid tools are standard; the contribution here is the explicit physical application and exact bounds in the rank problem.

\section*{6. The precise quiver-Hom overlap and prior-art subtraction}

The rank computation is not isolated from earlier representation theory. Use a star quiver with central vertex \(0\) and \(b_i\) arrows from leaf \(i\) to \(0\). Let \[
\alpha_0=\beta_0=d,\quad \alpha_i=r_i,\quad
\beta_i=b_i d-r_i.
\] At a generic representation of dimension \(\alpha\) the stacked arrows give an injection with image \(U_i\subset(\mathbb C^d)^{b_i}\) of dimension \(r_i\). At a generic representation of dimension \(\beta\), the stacked arrows give an injection with image \(V_i\) of codimension \(r_i\). A morphism is uniquely determined by its central map \(F\) because each target stack is injective; its leaf maps exist precisely when \((F\otimes I_{b_i})U_i\subset V_i\) (up to a fixed coordinate ordering). These conditions mean that \(F\) annihilates the paired product spaces under the bilinear trace duality. Hence the generic product span \(R\) satisfies \[
\operatorname{hom}(\alpha,\beta)=d^2-R,\qquad
\langle\alpha,\beta\rangle=d^2-S,\qquad
\operatorname{ext}(\alpha,\beta)=S-R.
\tag{10}
\] The Euler identity follows by summing vertex products and subtracting arrow products; the leaf contribution is \(r_i(b_id-r_i)-b_ir_i d=-r_i^2\).

Schofield {[}5{]}, Theorem 5.4, computes generic Ext using general subdimension vectors. Derksen--Weyman {[}6{]}, Theorem 2.17 and Corollaries 2.18--2.19, give the recursive formulas and characteristic/scaling consequences. For example, \[
\operatorname{ext}(\alpha,\beta)=\max_{\gamma\hookrightarrow\alpha}(-\langle\gamma,\beta\rangle)
\] where \(\gamma\hookrightarrow\alpha\) means a general representation has such a subrepresentation; the test is \(\operatorname{ext}(\gamma,\alpha-\gamma)=0\). This is an already published, general, finite recursive decision method. In particular we make \textbf{no claim of the first generic rank algorithm, characteristic independence, or proportional rank scaling}. Our criterion is a closed-form evaluation of the vanishing of this Ext quantity for the matched rank profiles, followed by a physical specialization and exact constructive witness bounds. The proof in Section 3 needs neither this recursion nor a characteristic-zero algebraic-geometric theorem. Our direct comparison was executed independently on 575 small star-quiver profiles, including violations of the square budget and mixed scalar constraints.

\textbf{Related real-symmetric result is prior mathematics.} For real POVMs with extremality taken in the real-symmetric PSD convex set, replace \(S\le d^2\) by \(\sum_i\binom{r_i+1}{2}\le\binom{d+1}{2}\). This criterion, the pair constraint and total-rank constraint suffice as a direct transfer of Carlini--Catalisano--Geramita {[}7{]}, Theorem 3.2: generic disjoint projective linear spaces of dimensions \(r_i-1\) in \(\mathbb P^{d-1}\) impose the expected number of independent quadratic conditions. The dual is exactly the direct sum of their symmetric square matrix spaces in the undersaturated case. Nonvanishing of a minor with real coefficients gives real frames by polynomial density, and intersecting with the full-span condition plus common real whitening gives the real POVM. The one-outcome case is immediate. Necessity is the real-symmetric perturbation argument and dimension count. This is a useful transfer but not a new solution of the underlying quadratic postulation theorem. Real-symmetric convex extremality is not asserted to imply complex POVM extremality, and we do not generalize it here to real flagged instruments. This closes the real-POVM variant of the editorial moonshot by attribution, not by independent novelty.

\section*{7. Reproducibility and limitations}

The finite checks (verify\_rank\_closure.js and its recorded output REPLAY.json) cover the finite integer inequalities, literal small finite-field rank and zero-product counts, the generic Ext recursion, and exact witness constructions. The exact counts are 151,675 admissible relation-rank strata (24,400 with a heavy scalar tag, 44,022 with \(L>2d\), and 199 equality cases), 1,086 enumerated finite-field matrices, 7,371 literal matrix pairs, and 575 star-quiver profiles. All 1,851 distinct admissible nonzero-rank POVM profiles through dimension seven (1, 4, 13, 47, 142, 436, 1208 by dimension) have a verified raw witness in (7), plus five named repeat or flagged controls. Each positive witness checks both product and stack rank, using Gaussian-integer reduction \(i\mapsto469\) mod 1009, where \(469^2=-1\) mod 1009. A nonzero modular minor proves the literal exact complex determinant is nonzero; a zero modular determinant alone would not prove nonexistence. The hostile \(d=5\) profile \((b,r)=(1,4),(2,3)\) has product rank 24 in the test, while the universal impossibility is established by Section 2, not by a finite sample.

Seven rational Cayley witnesses were computed using exact Gaussian-rational arithmetic, with exact equations \((I-iH)W=(I+iH)_{[:,1:d]}\) and \(W^*W=I_d\) checked before modular verification of independence. They include three previously studied dimensions 5--7, two mixed-output controls, and small full-product-rank examples. Stored integer \(H\) and seeds allow reproduction; the largest observed rational component had 102 bits. A separate normalized witness generator and checker (cayley\_witness.py) writes or verifies integer-numerator certificates with a shared positive denominator. Its six seeded regression cases include zero-rank and mixed-output tags, and the previously known dimension-seven case with eight outcomes; the latter gave joint product rank 42 and a 434-bit shared denominator. The older 102-bit statistic describes only the earlier seven controls. The new verifier tests the exact joint trace identity and all product columns, using a full-rank modular certificate or an exact Gaussian-rational rank fallback. See the self-test receipt (cayley\_witness\_selftest.json). These finite checks are supplementary to the general proofs and the Python program is not itself verified by Lean. No claim of uniform random distribution is made for the deterministic pseudorandom test seeds.

The numerical equivalences for complex measurements and flagged instruments have also been checked in Lean. Complexity estimates are written arguments.

\section*{Research process}
John Tripodo directed the research and selected the questions. AI systems contributed substantially to the mathematics, proof development, checking and writing. This manuscript has not undergone journal peer review.
\section*{References}

{[}1{]} E. Haapasalo and J.-P. Pellonpää, \emph{Effective methods for constructing extreme quantum observables}, J. Phys. A: Math. Theor. 53 (2020), 245301. DOI 10.1088/1751-8121/ab8d52; \href{https://www.utupub.fi/server/api/core/bitstreams/ffeccf4e-829b-4d86-88b0-c3e629c918e4/content\#page=9}{final journal manuscript in the University of Turku repository}, §2, §4 and Theorem 7; compare \url{https://arxiv.org/abs/1809.09935}. The final §4 supersedes the earlier v1 list of unresolved examples.

{[}2{]} H.-J. Schmidt, \emph{Reduction and extremality of finite observables}, arXiv:1903.12000 (2019), §§3, 7.1--7.5, \url{https://arxiv.org/abs/1903.12000}.

{[}3{]} G. M. D\textquotesingle Ariano, P. Lo Presti and P. Perinotti, \emph{Classical randomness in quantum measurements}, J. Phys. A: Math. Gen. 38 (2005), 5979--5991, \url{https://arxiv.org/abs/quant-ph/0408115}.

{[}4{]} G. M. D\textquotesingle Ariano, P. Perinotti and M. Sedlák, \emph{Extremal quantum protocols}, J. Math. Phys. 52 (2011), 082202, DOI 10.1063/1.3610676, \url{https://arxiv.org/abs/1101.4889}, Theorem 5 and Corollary 4.

{[}5{]} A. Schofield, \emph{General representations of quivers}, Proc. London Math. Soc. (3) 65 (1992), 46--64, DOI 10.1112/plms/s3-65.1.46, Theorem 5.4.

{[}6{]} H. Derksen and J. Weyman, \emph{The combinatorics of quiver representations}, Ann. Inst. Fourier 61 (2011), 1061--1131, \url{https://numdam.org/item/AIF_2011__61_3_1061_0/}, Theorems 2.7, 2.17 and Corollaries 2.18--2.19.

{[}7{]} E. Carlini, M. V. Catalisano and A. V. Geramita, \emph{Subspace arrangements, configurations of linear spaces and the quadrics containing them}, J. Algebra 362 (2012), 70--83, DOI 10.1016/j.jalgebra.2012.03.023, \url{https://arxiv.org/abs/0909.3802}, Theorem 3.2.

{[}8{]} TrureTuring, \emph{The rank vector (3\(_2\),2\(_6\))\(_7\) is realized by an extreme POVM}, \url{https://www.trureturing.org/research/haapasalo-pellonpaa-2020-extreme-povm-rank-vector-three-three-two-six/}. Public dossier reports a kernel-checked finite witness; its full external Lean replay was not independently executed here.

\end{document}